\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,textwidth=6.5in,vmargin=0.96in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=blue,citecolor=blue]{hyperref}
\hypersetup{pdftitle={Sorting networks of size 6.927805 N log2 N + O(N)},
 pdfauthor={Anton Totomanov}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathcal F}
\newcommand{\lgx}{\log_2}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\cost}{\operatorname{cost}}
\title{Sorting networks of size $6.927805\,N\log_2 N+O(N)$\\[3pt]
\large Image collisions at the first layer of a subtree}
\author{Anton Totomanov\\
\small Independent Researcher \quad $\cdot$ \quad ORCID: \href{https://orcid.org/0009-0006-9055-602X}{0009-0006-9055-602X}\\
\small \texttt{totomanov@protonmail.com}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that $6.927805\,N\log_2 N+O(N)$ comparators suffice to sort
$N$ keys in a fixed network. In a tree of pairwise comparisons the
two orders of each mixed binary pair give the same child words.
Counting the inputs with a common image gives a sharper bound on
the total entropy cost of the splits below each node. A potential
with separate factors for variance and remaining cost contracts by
$0.9347$ per level, up to a uniform additive error. We give a rational
certificate for the contraction and derive the sorting bound by
sweeping a reserve of wires in both directions. The construction is
existential and the constant in the linear term is very large.
A proof in Lean covers the Boolean theorem for every positive integer
$N$.
\end{abstract}

\section{Introduction}

Compare the four pairs
\[
 11,\quad 01,\quad 10,\quad 00
\]
and send their minima to one child and their maxima to the other.
The children receive $1000$ and $1110$. Four inputs give these very
same two words. However many comparisons we append below the split,
a failure on one of the four inputs is a failure on all four.

We use this observation to choose a network by the probabilistic
method. In estimating the probability that \emph{some} input fails
we can count each of these four witnesses with weight $1/4$.
The saving can be exponential in the width. We take it at the first
layer of each subtree, leaving the network unchanged.

Let $S(N)$ be the minimum number of comparators in a fixed network
sorting $N$ keys from an arbitrary total order. A comparator on
$i<j$ puts the smaller key at $i$ and the larger at $j$.
Write $\lgx$ for the binary logarithm and $\ln$ for the natural one.

\begin{theorem}\label{main}
There is an absolute constant $C$ such that for every integer $N\ge1$,
\[
 S(N)\le 6.927805\,N\ceil{\lgx N}+CN .
\]
In particular $S(N)\le 6.927805\,N\lgx N+O(N)$.
\end{theorem}

The coefficient is below seven. The saving over the subtree budget
bound~\cite{subtree} is $0.396670\,N\lgx N$ in the leading term.
The two constructions use the same procedure to turn a small cover
of a binary image into a sorter. They differ in the price of the cover.

\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Construction & Year & Bound or method\\
\midrule
Ajtai, Koml\'os and Szemer\'edi~\cite{aks} & 1983 & $O(\log N)$ depth, $O(N\log N)$ size\\
Paterson~\cite{paterson} & 1990 & Improved logarithmic depth\\
Seiferas~\cite{seiferas} & 2009 & Simplified logarithmic-depth construction\\
Goodrich~\cite{goodrich} & 2014 & Zig-zag sweeps, $O(N\log N)$ size\\
Subtree budget~\cite{subtree} & 2026 & $7.324475\,N\lgx N+O(N)$ gates\\
Image collision, this paper & 2026 & $6.927805\,N\lgx N+O(N)$ gates\\
\bottomrule
\end{tabular*}
\end{center}

We count gates only. The sweeps may have large depth. The scale of
the result is also worth stressing. One period divides an error
allowance by $2^{R-80}$ with $R=2^{208}$. A single copy of the
compressor has more than $2^{16R}$ wires. The linear term pays for
exact sorting below this scale. The bound gives no useful estimate
at ordinary widths.

\paragraph{Where the saving occurs.}
On a binary input the compressor makes many nearly constant blocks.
It can leave a block of ones at the far left. For this part of the
argument we care only how many bits must change to obtain a word
constant on each block. Sections~\ref{coversec} and~\ref{certsec}
bound that number simultaneously for all inputs. The depth per bit
of compression falls from about $11.06$ to $154/15$, at half a gate
per wire per level.

A second tree can be chosen for a prescribed family of words, in
particular the blockwise constant words. It orders them approximately
at a cost of at most $1.794350R$ gates per wire. There is one difficulty
with using this locally. A bit can have arbitrarily far to go before
it reaches its side of the final cut. We allow such journeys only on
a small reserve of wires and compress those wires a second time.
Sections~\ref{tools}--\ref{finishsec} give the transfer argument
of~\cite{subtree} in full, with the new cover and price.

\subsection*{Binary words and fixed wiring}

A threshold commutes with minimum and maximum. Any inversion of
distinct output keys survives a threshold between them, so sorting
binary words suffices~\cite{knuth}. For a word $x$ of length $n$ with
$z$ zeros put $s_z=0^z1^{n-z}$. Write $P_i$ for the number of ones
in the first $i$ positions and $Z_i$ for the number of zeros after
position $i$. The error is
\[
 e(x)=P_z=Z_z=\max_{0\le i\le n}\min(P_i,Z_i).
\]
Indeed $Z_i-P_i=z-i$, and the two counts are respectively
nonincreasing and nondecreasing. Deletion cannot increase error,
since every cut after deletion comes from a cut of the original word.

For equal lengths let
\[
 \Delta(x,y)=\max\{|\{i:x_i>y_i\}|,|\{i:y_i>x_i\}|\}.
\]
Both directed counts satisfy the triangle inequality and decrease
weakly under projection. For any common network $f$, even with fixed
permutations, $f(x\wedge y)\le f(x)\wedge f(y)$. Taking weights
and using conservation proves that neither directed count increases.
Comparing counts at each cut gives
\[
 |e(x)-e(y)|\le\Delta(x,y),\qquad e(x)=\Delta(x,s_z).
\]
A family of centers covers a set of words with radius $a$ if every
word in the set has $\Delta$ distance at most $a$ from some center.
For product covers on disjoint
positions both radii and logarithms of sizes add as upper bounds.

We allow fixed permutations and arbitrary comparison ports during
the construction. Carry wire indices through the permutations and
send the smaller index to the minimum port of each gate. Induction
writes the result as an increasing-index network followed by a fixed
permutation $\pi$. The increasing part fixes every $s_z$, so for an
exact sorter $\pi$ fixes them all and is the identity. For a general
network $f$ we can remove $\pi$ at the following price:
\begin{equation}\label{orient}
 e(\pi^{-1}f(x))=\Delta(f(x),f(s_z))\le e(f(x))+e(f(s_z)).
\end{equation}
Increasing gates can only decrease prefix ones and suffix zeros.

Padding on the right with high sentinels preserves the error. Give
the sentinels a value above both bits and threshold them to ones.
Their paths are fixed since they always win a mixed comparison.
Erase these paths and bypass the mixed gates, keeping the other
outputs in relative order. Deletion can only improve the error.
We may retain any permutations until the exact sorter is complete.

\section{The cost of a common image}\label{coversec}

Call a positive integer dyadic if it is a power of two. In this
section any integer $R\ge400$ will do. In the sorting argument
we take $R=2^{208}$.

\begin{proposition}[Compression]\label{cover}
Put
\[
 D=\ceil{154(R+32)/15},\qquad m=2^{6R},\qquad r=2^D m.
\]
There is a network of $Dr/2$ gates on $r$ wires with $2^D$ disjoint
output blocks of size $m$. For every binary input their one counts
$u_v$ satisfy
\[
 \sum_v\min(u_v,m-u_v)\le r\,2^{-R-18}.
\]
The binary image has a cover of this radius with $2^{2^D}$ centers
and log size at most $r/2^{R+14}$.
\end{proposition}

Build a complete binary tree of depth $D$. At each internal node
shuffle uniformly, apply a $K_2$ comparator to each successive pair
and split by port.
All shuffles are independent and will be fixed before use. At width
$n$ and density $p$, let $b$ pairs be mixed. The two child densities
are
\[
 l=p-d,\qquad s=p+d,\qquad d=b/n,\qquad 0\le d\le\min(p,1-p).
\]
The fraction of \emph{pairs} that are mixed is $2d$.
Write $h(x)=-x\ln x$ with $h(0)=0$, and $H(x)=h(x)+h(1-x)$.
Define
\[
 \mathcal J=h(l)+2h(d)+h(1-s),\quad I=H(p)-\mathcal J/2,\quad
 B=\mathcal J-2d\ln2 .
\]
Here $B=h(l)+h(2d)+h(1-s)\ge0$ is the entropy of the three
unordered pair types. Also $2I$ is the relative entropy of the law
$(l,d,d,1-s)$ with respect to the product of its two marginals of
density $p$. It is nonnegative by summing
$q_i\ln(q_i/w_i)\ge q_i-w_i$ on the support of $q$.

On a realized tree give leaves charge zero and internal nodes charge
\begin{equation}\label{charge}
 C_v=I_v+\tfrac12(C_{v0}+C_{v1}).
\end{equation}
Thus $n_v C_v$ sums $n_w I_w$ over all internal nodes $w$ of the
subtree at $v$, where $n_w$ is the width. The charge is used only
in the proof.

\begin{lemma}[Depth-one image collision]\label{fiber}
One choice of the tree satisfies, at every internal node $v$ and
for every word entering that node,
\begin{equation}\label{bonus}
 C_v+d_v\ln2\le H(p_v)+\eta,\qquad \eta=2^{-3R}.
\end{equation}
\end{lemma}
\begin{proof}
Fix an entering word of length $n$ and weight $np$. The shuffle
gives equal probability to all $\binom n{np}$ arrangements.
For the specified split the multinomial count of pair types with
fractions $l,2d,1-s$ is at most $\exp(nB/2)$, by retaining its
term in the expansion of $(l+2d+1-s)^{n/2}$. There are $2^b$
orientations. The denominator is at least $\exp(nH(p))/(n+1)$,
since $np$ is a mode of the binomial law of parameter $p$ by
successive ratios. Thus the split has probability at most
$(n+1)\exp(-nI)$, also for the two constant words.

For a fixed starting weight prescribe the count in the minimum
child at every split of the subtree. This profile determines all
counts and charges. With $q=n/m$ leaves there are $q-1$ splits.
Expose the shuffles in parent-before-child order. Conditional on the
past the next bound holds for every arrangement, so the probability
of the profile on the given word is at most
\[
 (r+1)^{q-1}\exp(-nC_v).
\]

Now fix the shuffles. The fiber of any realized pair of child words
has size $2^b$, all of the same weight. Reverse any subset of the mixed
pairs after the first shuffle and undo that shuffle to obtain the
new inputs. The two child words $(y_0,y_1)$ are unchanged, position
by position, and the unmixed pairs are forced. Consequently the
indicator that the profile occurs is
bounded by $2^{-b}$ times the number of words realizing it. Taking
expectations and using $\binom n{np}\le\exp(nH(p))$ bounds the
probability of occurrence by
\[
 (r+1)^{q-1}\exp\{n(H(p)-C_v-d\ln2)\}.
\]
Without this multiplicity the same argument gives only
$C_v\le H(p_v)+\eta$.

For a violation of~\eqref{bonus} the exponential factor is below
$\exp(-n\eta)$. Summing over at most $r+1$ weights and $(r+1)^{q-1}$
profiles gives at most $(r+1)^{2q-1}\exp(-q2^{3R})$ at this root.
As $D<12R$, we have $\ln(r+1)<19R$. Even after multiplication by
$r$ this bound is below one, uniformly in $q$. A union bound over
the fewer than $r$ roots proves the lemma.
\end{proof}

We used only the first layer at the chosen root. Reorienting a
pair farther down might give child words incompatible with the
comparisons above it. We never multiply these multiplicities along
a path. Instead, applying~\eqref{bonus} at the parent and dropping
the bonus at each child gives, with $p_0=l,p_1=s$,
\begin{equation}\label{joint}
 0\le C_i\le H(p_i)+\eta,\qquad C_0+C_1\le B+2\eta .
\end{equation}
Here and below $C_i$ denotes a child charge. The joint bound follows
by subtracting $2I$ in~\eqref{charge}. It is the place where the
lost orientations constrain the next two subtrees.

For instance the four pairs in the introduction give $p=1/2$ and
$d=1/4$. Here $I=0$. The old parent bound permits a sum of child
charges as large as $2\ln2$ before slack. Even the separate child
bounds permit $2H(1/4)$. The new parent bound gives
$(3/2)\ln2<2H(1/4)$. Thus it can help even at a split with no
large-deviation cost.

\subsection{Two factors for a split}

Put
\[
 X(p)=p(1-p),\qquad Y_0(p)=\tfrac{13}{25}H(p)-\tfrac45 X(p),
 \qquad \rho=\tfrac{9347}{10000}.
\]
The potential is
\begin{equation}\label{pot}
 W(p,C)=X(p)^{3/8}\bigl(Y_0(p)+C\bigr)^{4/8}.
\end{equation}
The first factor benefits from separating the children, since their
average variance is $X(p)-d^2$. When $d=0$ there is no such gain,
but $I=H(p)/2$ is spent at once. The second factor accounts for this
expenditure. Both factors are nonnegative, since $-\ln x\ge1-x$
gives $H(p)\ge2X(p)$ and hence $Y_0(p)\ge(6/25)X(p)$.

\begin{lemma}[Split inequality]\label{dual}
For every allowed $p,d$ there are positive $w_i,v_i$ and nonnegative
$a_0,a_1,u$ such that
\begin{align}
 v_i&\le 1+a_i+u,\qquad
 \sum_{i=0}^1(w_i^3v_i^4)^{-1}\le 2\rho^8,\label{weights}\\
 A_X&=2X(p)-\sum_i w_i X(p_i)\ge0,\label{ax}\\
 A_Y&=2(Y_0(p)+I)-\sum_i\bigl(v_iY_0(p_i)+a_i H(p_i)\bigr)-uB
 \ge0.\label{ay}
\end{align}
\end{lemma}

Section~\ref{certsec} proves the lemma by rational arithmetic.
The separate prices $a_i$ pay for the individual constraints
in~\eqref{joint} and $u$ pays for the joint one.

\begin{lemma}\label{decay}
On the tree of Lemma~\ref{fiber}, every split satisfies
\[
 \tfrac12\sum_i W(p_i,C_i)\le \rho W(p,C_v)+\sqrt{3\eta}.
\]
\end{lemma}
\begin{proof}
Clip each $C_i$ at $H(p_i)$, then remove any excess of their sum
over $B$ from the two remaining amounts. Since $B\ge0$, this gives
$0\le c_i\le\min(C_i,H(p_i))$ with $\sum c_i\le B$ and
$C_i-c_i\le3\eta$ by~\eqref{joint}. Put $X_i=X(p_i)$,
$Y_i=Y_0(p_i)+c_i$ and $Y=Y_0(p)+C_v$. Then
\[
 \sum_i v_iY_i\le
 \sum_i\bigl(v_iY_0(p_i)+C_i+a_iH(p_i)\bigr)+uB\le 2Y
\]
by~\eqref{ay} and~\eqref{charge}. H\"older's inequality gives
\begin{align*}
 \sum_i X_i^{3/8}Y_i^{4/8}
 &\le \Big(\sum_i w_i X_i\Big)^{3/8}
       \Big(\sum_i v_i Y_i\Big)^{4/8}
       \Big(\sum_i(w_i^3v_i^4)^{-1}\Big)^{1/8}\\
 &\le (2X(p))^{3/8}(2Y)^{4/8}(2\rho^8)^{1/8}
 =2\rho W(p,C_v).
\end{align*}
For the first line divide each of the three lists by its sum and
apply weighted arithmetic-geometric mean termwise, with the zero
cases immediate. Restoring a clipped amount increases the potential
by at most $\sqrt{3\eta}$ since $X_i\le1$ and the square root is
subadditive.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cover} assuming Lemma~\ref{dual}]
At the root $W\le4$ by $H\le1$ and~\eqref{bonus}. For
$f=\min(p,1-p)$ we have $X(p)\ge f/2$ and $Y_0(p)\ge3f/25$.
Thus $W(p,0)\ge(f/2)^{3/8}(3f/25)^{4/8}\ge f/4$ by taking eighth
powers and using $f\le1/2$. Average Lemma~\ref{decay} over each
level. Since $2^{15}\cdot9347^{154}\le10000^{154}$,
\[
 \frac1r\sum_v\min(u_v,m-u_v)
 \le 16\rho^D+\frac{4\sqrt{3\eta}}{1-\rho}
 \le 16\cdot 2^{-R-32}+128\cdot 2^{-3R/2}<2^{-R-18}.
\]
Each level uses $r/2$ gates. Rounding each leaf to its majority,
with ties rounded to zero, changes precisely the minority count
in Hamming distance, which dominates $\Delta$. The family of all
blockwise constant words has log size $2^D\ln2\le r/2^{R+14}$.
Any final permutation can be absorbed in the labels of the blocks.
\end{proof}

\section{A rational certificate for the split inequality}\label{certsec}

By complementation it suffices to take $0\le p\le1/2$, interchanging
children when necessary. Write $d=pz$ with $0\le z\le1$.
For fixed weights put $c=1+u$, $c_i=(13/25)v_i+a_i$. Expanding
\eqref{ay} gives
\begin{equation}\label{expand}
\begin{split}
 A_Y={}&\tfrac{76}{25}H(p)-c\mathcal J-c_0 H(l)-c_1 H(s)
       +2ud\ln2\\
      &+\tfrac45\bigl(v_0 X(l)+v_1 X(s)-2X(p)\bigr).
\end{split}
\end{equation}
We describe the finite checks in detail. All decimal weights and
all endpoints in them are rational.

\paragraph{Logarithms.}
For $1\le x\le2$ put $y=(x-1)/(x+1)$. Integrating the geometric
series gives
\[
 0\le\ln x-2\sum_{j=0}^5\frac{y^{2j+1}}{2j+1}
 \le\frac{2y^{13}}{13(1-y^2)}\le y^{13}.
\]
Enclose $y$ on the grid of step $2^{-28}$, multiply successively
by the exact $y^2$ rounding outwards, and round each summand
outwards on the same grid. Add the upper bound for $y^{13}$ on
the upper side only. In particular
$186065246\le2^{28}\ln2\le186065424$.
For $0<x\le1$ take the least $k\ge0$ with $2^kx\ge1$ and use
$-\ln x=k\ln2-\ln(2^kx)$. Write underlines and overlines for
the resulting lower and upper bounds, also after forming $H$.
For positive $q$ we use the affine upper bound
\[
 h(x)\le T_q(x)=x\bigl(\overline{-\ln q}-1\bigr)+q
 \qquad (x\ge0).
\]
It follows from the tangent at $q$, including $x=0$ by continuity.

\subsection{The sparse interval}

Put $\epsilon=2^{-15}$. For $0<p\le\epsilon$ write
$e=1-z$, $t=1+z$, $L=-\ln p$. Then $l=pe$, $s=pt$.
Use the following weights, all entries after the interval multiplied
by $1000$. In every row $a_1=0$.
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$z$ & $w_0$ & $w_1$ & $v_0$ & $v_1$ & $a_0$ & $u$\\
\midrule
$[0,1/2]$       & 999&1000&1265&1080&185&80\\
$[1/2,11/16]$   & 999&1000&1375&1032&343&32\\
$[11/16,3/4]$   &1204& 962&1285&1042&243&42\\
$[3/4,25/32]$   &1293& 958&1265&1038&227&38\\
$[25/32,13/16]$ &1292& 964&1285&1030&255&30\\
$[13/16,29/32]$ &1212& 978&1430&1010&420&10\\
$[29/32,1]$     &1487& 976&1435&1000&435&0\\
\bottomrule
\end{tabular}
\end{center}
For each row check~\eqref{weights}. The following affine expressions
are nonnegative at both endpoints:
\[
 2-w_0e-w_1t-2\epsilon,\qquad
 k=\tfrac{76}{25}-ct-c_0e-c_1t .
\]
The first bounds $A_X/p$ from below. The second is the coefficient
of $L$ in $A_Y/p$. Indeed $h(px)/p=xL+h(x)$ and
$x(1-x)\le h(1-x)\le x$ for $0\le x\le1$, by the logarithm
inequality at $1-x$ and its reciprocal.

Let $z_*$ be the midpoint of the row and $e_*,t_*$ the corresponding
values. Using $L\ge15\,\underline{\ln2}$ and the tangents above
gives the following lower bound for $A_Y/p$:
\begin{align*}
 &15k\,\underline{\ln2}-(c+c_0)T_{e_*}(e)-2cT_{z_*}(z)
 +c_1\bigl(t(\underline{\ln t_*}+1)-t_*\bigr)
 +2uz\,\underline{\ln2}\\
 &\quad+\tfrac{76}{25}(1-\epsilon)-ct-c_0e-c_1t
 +\tfrac45\bigl(v_0 e+v_1 t-2-(v_0+4v_1)\epsilon\bigr).
\end{align*}
Here the $t$ term uses the lower tangent to $t\ln t$, and the
last line uses $e^2\le1$, $t^2\le4$. Substitution gives nonnegative
values at both ends of all seven rows, hence on each whole interval
by affinity. At $p=0$ both margins vanish and the first row suffices.

\subsection{Rescaling a pair of weights}

For larger $p$ a single set of weights can give one positive and
one negative margin in a small cell. The following change permits
a trade between the margins. Write $X=X(p)>0$ and put
\[
 Y_* =Y_0(p)+H(p)-d\ln2,\qquad K=\frac{3Y_*}{4X}.
\]
Suppose~\eqref{weights} holds and
\begin{equation}\label{combined}
 u<3/4,\quad 8X+3A_X>0,\quad 8uX-3A_X\ge0,\quad A_Y+KA_X\ge0 .
\end{equation}
Set $\delta=-A_X/(2X)$, $\alpha=1+\delta$, $\beta=1-3\delta/4$.
Then $\alpha,\beta>0$ and $u+3\delta/4\ge0$. Replace
\[
 w_i\mapsto w_i/\alpha,\quad v_i\mapsto v_i/\beta,\quad
 a_i\mapsto a_i/\beta,\quad u\mapsto (u+3\delta/4)/\beta .
\]
The linear constraints in~\eqref{weights} persist since
$\beta+3\delta/4=1$. The inverse-power sum is multiplied by
$\alpha^3\beta^4\le1$ by arithmetic-geometric mean, since
$3\alpha+4\beta=7$. The new $X$ margin is zero. For the other,
$2(Y_0(p)+I)+B=2Y_*$ gives
\[
 \beta A_Y^{\rm new}
 =A_Y-\tfrac34\delta\bigl(2(Y_0(p)+I)+B\bigr)=A_Y+KA_X .
\]
Thus~\eqref{combined} suffices for Lemma~\ref{dual}.

\subsection{Checking four corners}

For $j=2,\ldots,15$ start with
$[2^{-j},2^{1-j}]\times[0,1]$ in the $(p,z)$ plane. The certificate
bisects one coordinate at each internal vertex. A leaf gives four
positive integers in the order $w_0,w_1,v_0,v_1$, scaled by $10^5$.
After division set
\[
 u=(\min(v_0,v_1)-1)_+,\qquad a_i=(v_i-1-u)_+,
 \qquad x_+=\max(x,0).
\]
Check~\eqref{weights} by clearing denominators. The coordinate grid
has step $2^{-30}$. The checker requires exact products $d=pz$ on
this grid at the corners and at the grid midpoint, obtained by
rounding each midpoint down. Subscript $*$ denotes evaluation there.
It checks $d_*,l_*,1-s_*>0$.

For a cell $[p_-,p_+]\times[z_-,z_+]$ use the upper tangent
$U_q(x)=(1-2q)x+q^2$ to $X(x)$. Form corner values
\begin{align*}
 L_X&=2X(p)-w_0U_{l_*}(l)-w_1U_{s_*}(s),\\
 U_X&=2U_{p_*}(p)-w_0X(l)-w_1X(s).
\end{align*}
Form $L_Y$ from~\eqref{expand} by replacing $H(p)$ by
$\underline{H(p)}$, every negatively weighted $h(x)$ by
$T_{x_*}(x)$, $\ln2$ by its lower bound and $-2X(p)$ by
$-2U_{p_*}(p)$. Leave positive child variances unchanged.

Denote bilinear interpolation of corner data by brackets.
The functions $p,d,l,s$ are their own interpolants.
For a concave function of any of them, its interpolant is a lower
bound, by averaging with the four nonnegative corner weights.
The tangents are affine. It follows that throughout the cell
\[
 [L_X]\le A_X\le[U_X],\qquad [L_Y]\le A_Y,\qquad [X]\le X .
\]
Thus $L_X,L_Y\ge0$ at the four corners suffice. Otherwise use
\[
 K=\tfrac34\frac{(38/25)H(p)/p-z\ln2}{1-p}-\tfrac35 .
\]
By concavity and $H(0)=0$, $H(p)/p$ decreases. For $K_-$ take
$\underline{H(p_+)}/p_+$, $z_+\overline{\ln2}$ and denominator
$1-p_-$. For $K_+$ take $\overline{H(p_-)}/p_-$,
$z_-\underline{\ln2}$ and $1-p_+$. Check nonnegativity before
rounding down and up respectively to multiples of $10^{-4}$.
These bounds enclose $K$, since the numerator of the fraction
is then nonnegative. Check $u<3/4$ and at every corner
\[
 8X+3L_X>0,\quad 8uX-3U_X\ge0,\quad
 L_Y+K_-L_X\ge0,\quad L_Y+K_+L_X\ge0 .
\]
Interpolation proves the first two margin tests in~\eqref{combined}.
For the last one interpolate the final two tests, then take their
convex combination at the actual $K$. Since $K\ge0$, replacing the
interpolated lower bounds by the actual margins preserves the sign.

\begin{proof}[Completion of the proof of Lemma~\ref{dual}]
The recursive check in Section~\ref{verify} gives the following
leaf counts, in order of increasing $j$:
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrrrrrrrr@{}}
\toprule
$j$ &2&3&4&5&6&7&8&9&10&11&12&13&14&15\\
\midrule
Leaves &279&104&100&115&78&39&28&22&14&11&10&12&14&16\\
\bottomrule
\end{tabular}
\end{center}
Of the 842 leaves, 118 pass directly and 724 pass by rescaling.
Each bisection covers its parent, so the checks cover the closed
strips, including $z=0,1$. Together with the sparse calculation and
symmetry this proves the lemma.
\end{proof}

\section{Moving errors across blocks}\label{tools}

From now on $R=2^{208}$. We first give a sweep which will be used
on two different scales. Its useful feature is that the residual
load on a block is bounded in terms of the load that entered it.

\begin{lemma}\label{pair}
On two blocks of dyadic width $M$ with at most $M/5$ ones in all,
$132M$ gates suffice to leave at most a sixteenth of the original
left population on the left. All comparisons are increasing.
\end{lemma}
\begin{proof}
Induct on $M$. For $M=1,2$ there is nothing to do. Compare each
left wire to 36 independent uniform right wires, with replacement.
A left one which survives forces all its neighbors to end at one,
by monotonicity of the two populations at each wire during these
comparisons. Some choice leaves at most $M/40$ left ones. Indeed
the probability that any set larger than $M/40$ has all its neighbors
in a set of size at most $M/5$ is at most
$4^M(1/5)^{36M/40}<1$, by counting subsets on both sides.

Let $x\le M/40$ remain on the left. Compare each of its first
$3M/4$ wires to 32 independent uniform wires in its last quarter.
If $j>x/17$ ones survive in the first part, their neighbors occupy
at most $x-j$ places, hence at most
$k=\min(16j,\floor{M/40}-j)$. Ignore $k\le0$, which is impossible.
With $u=k/(16M)$ we have $j\ge Mu$ and $u\le1/680$.
The probability for any such set of size $j$ is at most
\[
 \binom{3M/4}j\binom{M/4}k(4k/M)^{32j}
 \le\left[\frac9{4u}\left(\frac3{64u}\right)^{16}
                      (64u)^{32}\right]^j<4^{-j}.
\]
Here $\binom nk\le(3n/k)^k$ follows from the term of degree $k$
in $(1+k/n)^n\le\exp(k)$. The bracket increases with $u$ and
is below $1/4$ at $1/680$. Summing over $j\ge1$ fixes a choice
leaving $j\le x/17$ for every input. Freeze the first part.

In the right block compare each wire of its first quarter to 24
uniform wires in the remainder. The same subset argument as at the
start gives at most $M/40$ survivors for some choice, since
$2^M(4/15)^{24M/40}<1$. The last quarter on the left and the first
on the right now contain at most $M/20$ ones together. Apply the
induction hypothesis twice to these quarters. Their joint load is
conserved, and the final left count is at most
$j+(x-j)/16^2\le x/16$. The cost in units of $M$ is at most
$36+24+6+2(132/4)=132$.
\end{proof}

\begin{lemma}[Two-sided reserve sweep]\label{sweep}
On a row of such blocks let $P_i$ count ones in the first $i$ blocks
and $Z_i$ zeros in the last $i$ blocks. For each integer $t\ge0$
a network costing at most $2(1+132t)$ gates per wire gives
\[
 P_i'\le16^{-t}P_{i+1}\quad(P_{i+1}\le M/5),\qquad
 Z_i'\le16^{-t}Z_{i+1}\quad(Z_{i+1}\le M/5)
\]
whenever the indicated blocks exist. Primes denote output counts.
\end{lemma}
\begin{proof}
Visit adjacent pairs from left to right. At each visit match the
two blocks perfectly and then use Lemma~\ref{pair} $t$ times.
The matching leaves at most the fresh right count on the left.
Through visit $i$ the joint count is at most $P_{i+1}$. The fresh
blocks are distinct and each left block is finished at its visit,
giving the first estimate by summation. Reflect and complement
for a return sweep. Both sweeps use increasing gates, so neither
can spoil the other's bounds on prefixes or suffixes. Each
direction costs at most $(1+132t)M$ per adjacent pair.
\end{proof}

\paragraph{Windows.}
On a multiple of $JW$ wires, $J\ge8$, take disjoint windows of $J$
blocks of width $W$, then eight blocks centered at each internal
junction. These latter windows are also disjoint. For the true cut
use its first window if it has margin at least $W$ at each internal
end, and otherwise the window centered at the nearby junction.
Only the proof selects a window. All windows are processed.

When the chosen window starts let $u$ ones precede it and $v$ zeros
follow it. If the true cut lies $q$ places inside, there are $q+u-v$
zeros in the window. Exact local sorting would leave $u+(v-u)_+$
errors. Comparing with this word in $\Delta$ shows that local
error at most $a$ gives
\begin{equation}\label{window}
 e_{\rm out}\le\max(u,v)+a .
\end{equation}
Increasing gates before the window preserve exterior upper bounds,
and increasing gates afterwards preserve this error bound.

\paragraph{Concentration.}
Suppose successive random choices are revealed, and given the past
the possible conditional expectations of $Y$ after reveal $i$ lie
in an interval of length $c_i$. For $s>0$ and $\sum c_i^2>0$,
\begin{equation}\label{conc}
 \Pr(Y-\E Y\ge s)\le\exp(-2s^2/\textstyle\sum_i c_i^2).
\end{equation}
For the centered increment $U$ of conditional expectation the
conditional log moment generating function at $t$ has second
derivative equal to the variance under weights proportional to
$\exp(tU)$. This is at most $c_i^2/4$ by measuring from the interval
midpoint. The value and slope at zero vanish. Integrate twice,
condition backwards and apply Markov's inequality at
$t=4s/\sum c_i^2$. Negation gives the other tail. For sampling
without replacement couple two possible next choices by a
transposition in the remaining order. A bound on the resulting
change of $Y$ then suffices for $c_i$.

\section{Polarization on a prescribed family}\label{familysec}

\begin{proposition}\label{family}
Let $n,T$ be positive integers with $n\le2^R T$. For a nonempty
family $\F$ of binary words of length $n$ with $\ln|\F|\le8T$ and
$e(x)\le2^R T$ for each $x\in\F$, one increasing network of size
at most $1.794350Rn$ gives error at most $T$ on all of $\F$.
\end{proposition}

Here we can choose the wiring after seeing the entire family.
We estimate the failure probability for a single word, paying for
the size of the family only at the end of each reduction.

\subsection{The average depth of a stopped tree}
In this section put
\[
 \mu=64,\quad b=2^\mu,\quad h=b+2\mu,\quad K=2^h,\quad
 d=8b(h+1),\quad \gamma=1-\frac1{2\ln2}.
\]
For independent uniform inputs on $[0,1]$ divide the interval into
$K$ equal bins. At a node of distribution function $F$ compare two
independent copies. The maximum and minimum have distribution
functions $F^2$ and $2F-F^2$. Follow a fair branch. Stop when some
bin has mass at most $1/K$ strictly to its left and at most $1/K$
strictly to its right, or at depth $d$. This decision uses only
the distribution at the node.

\begin{lemma}\label{stop}
At most a fraction $1/K$ of outputs reach the cutoff unfinished.
The number of gates per wire is at most
\[
 \tau=\frac{h+3\cdot2^{17}}{2\gamma}+6(\mu+1)(1+2^{19}).
\]
\end{lemma}
\begin{proof}
First follow the process without a cutoff, starting at any bin
distribution. A bin of mass $u$ occupies an interval of length $u$
on the probability axis. If its midpoint is $c$, put $\delta=2c-1$.
Its two possible new masses are $u(1\pm\delta)$. Hence each mass
is a martingale.

For $u\le31/32$ its expected square increases by at least
$2^{-16}u^2$ in two unrestricted steps. The first variance
$u^2\delta^2$ suffices for $|\delta|\ge1/256$. Otherwise both
child masses are at least $u/2$ and their midpoint parameters
$\delta\pm(1-\delta^2-u^2)/2$ have absolute value at least $1/64$.
The second variance suffices. Sum over bins and telescope on even
and odd times separately using $\sum u^2\le1$. With the masses
evaluated at time $j$ this gives
\begin{equation}\label{mass}
 \sum_{j\ge0}\E\left[\mathbf1_{\{\max u\le31/32\}}\sum u^2\right]
 \le2^{17}.
\end{equation}
We can extend stopped paths by fair steps and drop their later
terms. In particular the expected number of visits with
$1/2<\max u\le31/32$ is at most $2^{19}$.

The conditional expected decrease of entropy in bits is at least
$\gamma-3\sum u^2$. Indeed with $\phi(x)=x\lgx x$ and $\phi(0)=0$
it is the sum of $u(\phi(2c)+\phi(2-2c))/2$ over bins. Replacing
midpoint values by interval averages gives
$\int_0^1\phi(2x)\,dx=\gamma$. For either affine argument $V$ at a
uniform point of the interval, $\ln x\le x-1$ gives
\[
 \E\phi(V)-\phi(\E V)\le\frac{\Var V}{\E V\,\ln2}\le3u ,
\]
since $\Var V=u^2/3$ and $\E V\ge u$ on nonempty intervals.
The expected decrease is always nonnegative by concavity.
The initial entropy is at most $h$ and the final entropy is
nonnegative. Thus~\eqref{mass} bounds the expected number of active
steps with $\max u\le31/32$ by $(h+3\cdot2^{17})/\gamma$.

When some bin has mass above $1/2$, score each of its two tails of
mass $a$ by
\[
 L(a)=\lgx\min\{h,\max(1,\tfrac12\lgx(1/a))\},\qquad L(0)=\lgx h .
\]
Add the scores, use zero if no such bin exists and freeze at
stopping. The sum lies in $[0,2(\mu+1)]$. Above mass $31/32$ the
same bin remains above $1/2$ on both branches. Each tail squares
or grows by at most two with equal probabilities. For a nonzero
tail $\lgx(1/a)\ge5$, so growth loses at most $\lgx(5/4)<1/3$.
While active, at least one tail exceeds $1/K$ and gains a full
unit on squaring. Thus the expected gain is at least
$1/2-1/3=1/6$. Elsewhere losses occur only on the intermediate
visits already counted and cost at most $2(\mu+1)$ each.
Telescoping bounds the expected number of active steps above
$31/32$ by $12(\mu+1)(1+2^{19})$. All sums may first be stopped
at a finite time and then increased to the limit.

The expected time is at most $2\tau<4b$, with the numerical check
below. This holds conditionally from every unfinished node. Apply
Markov's inequality in $h+1$ successive intervals of $8b$ steps
to bound the unfinished fraction by $2^{-h-1}$.

To implement the tree on $2^d$ wires, each active history of length
$j$ has one representative from every consecutive group of $2^j$
inputs. Pair representatives from successive disjoint groups.
The two inputs to each comparison are independent. Stopped histories
bypass all later gates. The fraction following a branch equals its
fair probability, so the cost is half the mean truncated time per wire.
\end{proof}

\begin{lemma}\label{local}
For $2^d\mid n$ there is a distribution on increasing networks
of size at most $\tau n$ such that for each fixed word and $s>0$,
\[
 \Pr\{e_{\rm out}>2(4n/K+\sqrt n+s)\}\le2\exp(-2s^2/n).
\]
\end{lemma}
\begin{proof}
Precede disjoint trees by a uniform permutation. Arrange the
outputs by their predicted bins, assigning unfinished ones any bin.
First allow arbitrary ports. On independent uniform real inputs
threshold at $z/n$, with values below it called zeros. Predict zero
on bins strictly before the threshold bin and one elsewhere, using
an adjacent bin at an endpoint. This template is sorted. The expected
number of disagreements is at most $4n/K$, counting unfinished
outputs, finished outputs outside their bin and values in the
threshold bin. The last count uses conservation. Error is at most
the distance to this sorted template.

Correct the input to exactly $z$ zeros by flipping uniformly chosen
surplus bits. Exchangeability gives a uniform word at that weight
and the binomial variance bounds the expected number of flips
by $\sqrt n$. Nonexpansion bounds the increase in expected error
by the same amount. This is the distribution seen after shuffling
the given word. A transposition changes error by at most one by
the $\Delta$ bound. Expose the permutation and use~\eqref{conc}.
Test the given word and $s_z$ with the same wiring. A union bound
and~\eqref{orient} give the two factors of two.
\end{proof}

\subsection{One reduction at a large allowance}

Let $T_0$ be a positive power of two and $|\F|\le\exp(16T_0)$.
Suppose each word has error at most a dyadic $E\ge2^d T_0$.
Set
\[
 E'=2^{-b}E,\quad g=2^\mu,\quad J=2^{\mu/2},\quad
 W=4096gE,\quad A=JW/E=2^{108}.
\]
Pad high to a multiple of $JW$. These window parameters are local
to the proof of Proposition~\ref{family}.

\begin{lemma}\label{step}
A common increasing network reduces the error allowance to $E'$
at cost per padded wire at most
\[
 P=2(\mu+2)+\frac{2(1+132\ceil{(b+3)/4})}{J}+(1+8/J)\tau .
\]
\end{lemma}
\begin{proof}
Fix a word. The whole $W$-blocks before its true cut contain at
most $E$ ones together. The whole blocks after it contain at most
$E$ zeros. We gather both populations on a small set of wires.

In each block initially all wires are active. In each of $\mu+2$
rounds partition the active wires uniformly into groups of size
$g$, absorbing a remainder into the last group. Use independent
choices for each block and round. Extract a maximum by a tournament
and a minimum from the rest. Freeze both at fixed ports. Increasing
gates suffice by taking the extreme ports in physical order.
This costs fewer than two gates per active wire. The frozen set has
size at most $2(\mu+2)W/g\le W/J$ in each block. Enlarge it to a
reserve of $W/J$ wires after the last round.

Consider all whole blocks before the cut together. If $k$ active
ones hit $q$ groups, at most $X=k-q$ remain active. This is at
most the number of pairs of ones in common groups. Each same-block
pair meets with probability at most $2g/(W/2-1)\le8g/W$, so
$\E X\le4gk^2/W$ conditionally on the entering word.
Expose the $k$ marked slots without replacement in their respective
blocks. A transposition changes $q$ by at most one. For $k>0$
the upper tail at distance $s$ is at most $\exp(-2s^2/k)$
by~\eqref{conc}, and zero load needs no test.

Set $a_i=\max(E'/8,E\,2^{1-2^i})$. Then $a_0=E$,
$a_{\mu+2}=E'/8$ and $a_i^2\le2E a_{i+1}$. On entry at most $a_i$
the mean is at most $8gEa_{i+1}/W\le a_{i+1}/2$.
The probability of exceeding $a_{i+1}$ is at most
$\exp(-(E')^2/(128E))$. The same reasoning applies to zeros
after the cut because we also take a minimum. Except with probability
at most $2(\mu+2)\exp(-(E')^2/(128E))$, each exterior load off
the reserves is therefore at most $E'/8$.

Apply Lemma~\ref{sweep} to the reserves with $t=\ceil{(b+3)/4}$.
At a block boundary at least $W$ before the cut, the reserve prefix
including one further block had at most $E\le(W/J)/5$ ones.
The resulting total prefix has at most $16^{-t}E+E'/8\le E'/4$
ones, and the reflected suffix statement holds for zeros.

Use the two window passes of Section~\ref{tools}, drawing a fresh
network from Lemma~\ref{local} for each window. For this word we need
only test the selected window, conditioning on its entering word.
Its length $n$ is divisible by $2^d$ and at most $AE$. Hence
$4n/K\le E'/64$ and $\sqrt n\le E'/64$ by $h=b+128$ and
$d\ge2b+120$. Take $s=E'/64$. Except with probability at most
$2\exp(-(E')^2/(2048AE))$, local error is at most $E'/8$.
By~\eqref{window} the global error is then at most $E'/4+E'/8$.

A union bound over the family gives failure probability at most
\[
 2(\mu+3)\exp\bigl(16T_0-(E')^2/(2048AE)\bigr)<1 ,
\]
since $(E')^2/(2048AE)\ge2^{d-2b-119}T_0\ge(\mu+32)T_0$.
The three charges in $P$ pay for tournaments, reserve sweeps and
the two window passes. Since all gates are increasing, high padding
stays at the end and can be erased.
\end{proof}

\subsection{The remaining bits}

\begin{lemma}\label{small}
For integral $w\ge T_0$, at most $\exp(16T_0)$ words of length $n$
and error at most $2w$ can all be brought to error at most $w$
by one increasing network of size at most $2^{15}n$.
\end{lemma}
\begin{proof}
Use $2^{14}$ rounds. In each, assign positions independently to $w$
uniform lanes. Sweep consecutive positions in each lane forwards
and backwards in physical order. If a lane has a prefix one and a
suffix zero across the true cut, it corrects at least one error.
The forward sweep carries a one to the boundary. If it does not
cross, a zero reaches it on the return sweep.

While error exceeds $w$, mark $w$ errors of each sign. The number
of lanes hit by both marked sets has mean
$w(1-(1-1/w)^w)^2\ge w/4$. Changing one lane choice changes the
number by at most one. By~\eqref{conc} on the $2w$ choices, fewer
than $w/8$ such lanes occur with probability at most $\exp(-w/64)$.
Eight successes suffice. A failing path has at most seven successes.
Allowing seven exceptional rounds and conditioning successively
bounds the family failure probability by
\[
 \exp(16T_0)(2^{14})^7\exp(-(2^{14}-7)w/64)<1 .
\]
Each round uses at most $2n$ gates.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{family}]
If $T\ge n$ do nothing. Otherwise take $T_0$ the greatest power of
two at most $T$. Then $|\F|\le\exp(16T_0)$. Start at $2^{R+1}T_0$
and halve for free while the new allowance would still be at least
$n$. The first paid allowance is at most $2n$. Use Lemma~\ref{step}
while $E\ge2^d T_0$, erasing padding each time and passing to the
current image of the family. Its size cannot increase. Each step
spends $b$ bits, and fewer than $d$ halvings by Lemma~\ref{small}
suffice afterwards. The large allowances sum to at most $4n$ and
each incurs less than $AE$ padding. Thus
\begin{equation}\label{inner}
 \frac{\cost}{n}\le(P/b)(R+1)+2^{15}d+4AP .
\end{equation}
For a rational check replace $\ln2$ in $\gamma$ by the lower bound
$2\sum_{j=0}^{19}3^{-2j-1}/(2j+1)$. This increases $\tau$.
Substitution of $b=2^{64}$, $d=8b(b+129)$ and $J=2^{32}$ gives
$2\tau<4b$ and $P/b<1.79434975$. Therefore~\eqref{inner} is below
\[
 1.79434975(R+1)+2^{15}d+2^{111}b<1.794350R .
\]
\end{proof}

\section{From the cover to a smaller error allowance}\label{transfer}

A small absolute error in every block could add up to an arbitrarily
large error over a long array. To avoid this we enlarge the reserve
in each block until the leakage is proportional to the actual load.

\begin{lemma}\label{promote}
Let $E>0$, $t\ge0$ and let $f$ be a coordinatewise monotone map
between finite Boolean cubes. Suppose every input of weight at most
$2E$ gives at most $t$ ones on a specified output set $A$. There
is a fixed subset $B\subseteq A$ of size at most $t$ such that
every input of weight $k\le E$ gives at most $tk/E$ ones on
$A\setminus B$.
\end{lemma}
\begin{proof}
Start with $B$ empty. For a violation record the input and add its
one positions in $A$ to $B$. If the sum of recorded weights first
exceeds $E$, it is at most $2E$. The bitwise union of those inputs
forces all the added positions by monotonicity, more than $t$ in
total, a contradiction. At any earlier stage the union also gives
$|B|\le t$. Each addition grows $B$.
\end{proof}

Complementing both input and output gives the same assertion for
zeros. For a dyadic allowance $E$ now put
\[
 B=R-80,\quad E'=E/2^B,\quad J=2^{20},\quad W=J^2E,\quad V=W/J.
\]

\begin{proposition}[One period]\label{period}
For $E\ge r$ and $E'\ge2^{20}$, after padding high to a multiple
of $JW$, one network reduces error from at most $E$ to at most $E'$
on every input. Its cost per padded wire is at most
\begin{equation}\label{price}
 Q=(1+9/J)D/2+(1+8/J)1.794350R+420+(2+264t)/J ,
 \quad t=\ceil{(B+6)/4}.
\end{equation}
\end{proposition}
\begin{proof}
Tile each $W$-block with copies of Proposition~\ref{cover}.
The dyadic width $r$ divides $E,V,W$. For any such tiling on at
most $JW$ wires the product cover has log size at most $2^{-34}E'$
and radius at most $2^{-38}E'$, since $JW=2^{R-20}E'$.

\paragraph{Gathering.}
In each block use 210 rounds of the two tournaments from
Lemma~\ref{step}, now with $g=2^{32}$. At most $420W/g\le W/(2J)$
wires are frozen. Test all cover centers having at most
$2E+2^{-38}E'$ ones, and likewise for zeros. For the one test set
\[
 a_i=\max(E'/128,4E\,2^{1-2^i}).
\]
Then $a_0=4E$, $a_{210}=E'/128$ and $a_i^2\le8Ea_{i+1}$.
With $k\le a_i$ active ones, expose their slots successively.
Each repeat of a previously hit group has conditional probability
at most $4gk/W$ since at least $W/2$ slots remain. The next active
count is at most the number of repeats. For $\ell=\ceil{a_{i+1}}$
the probability of exceeding $a_{i+1}$ is at most
\[
 \binom{k}{\ell}(4gk/W)^\ell
 \le (12gk^2/(W\ell))^\ell\le2^{-\ell}.
\]
Choose the repeat times and condition successively for the first
bound. For the last use $96g/J^2\le1/2$. When $\ell>k$ failure
is impossible. The same argument applies to zeros. Summing over
210 rounds, the two signs and the centers gives failure probability
\[
 420\exp(2^{-34}E')2^{-E'/128}<1
 \qquad(E'\ge2^{20}).
\]
Thus one choice works simultaneously on the tested centers.

Every actual input with at most $2E$ ones has a tested center
after compression, by the radius bound. Nonexpansion therefore
leaves at most $E'/128+2^{-38}E'\le E'/64$ ones off the frozen set.
The dual assertion holds for zeros. Apply Lemma~\ref{promote} to
the entire block map, including compression, for each sign. Add both
exceptional sets to the frozen set and enlarge to $V$ positions.
This fits since $420W/g+2E'/64\le V$. With load $k\le E$ of either
sign in a block, at most $E'k/(64E)$ remain off its reserve.

\paragraph{Transport and a second cover.}
Use Lemma~\ref{sweep} only on reserves with the $t$ of~\eqref{price}.
At a block boundary at least $W$ before the true cut, the old prefix
including one further block had at most $E\le V/5$ ones. The swept
reserve prefix contains at most $16^{-t}E\le E'/64$ ones. The rest
adds at most $E'/64$ by the proportional guarantee. The reflected
suffix bound holds for zeros.

Tile each reserve again by the compressor. This preserves whole-block
counts. In a first window of $J$ blocks the unswept positions still
have the cover obtained by applying the gathering maps to the
original centers and projecting. Combine it with the fresh cover
on the reserves. We now have log size at most $2^{-33}E'$ and
radius at most $2^{-37}E'$, independently of the distance traveled
by any key.

Apply Proposition~\ref{family} to these centers with $T=E'/64$.
Indeed $JW=2^{R-20}E'\le2^R T$, so even a center in arbitrary
order meets the error hypothesis, and the log size is below $8T$.
Local error on actual words is at most $T+2^{-37}E'<E'/32$.

\paragraph{Junctions.}
At each internal junction take the window of length $8W$ from
Section~\ref{tools}. Compress the entire window afresh and use
Proposition~\ref{family} with the same $T$. Since $8W\le JW$, this
gives local error below $E'/32$ on every word. By~\eqref{orient}
the entire junction operation can be made increasing at local error
below $E'/16$. The fresh cover ensures the estimate applies also
to the sorted comparison word of that weight.

From the end of reserve recompression all gates are increasing.
The two exterior counts at the selected window are thus at most
$E'/32$ each when it starts. By~\eqref{window} the final error is
below $E'/32+E'/16<E'$. The three tilings touch fractions $1,1/J$
and at most $8/J$ of the wires. The two family contractions touch
fractions $1$ and at most $8/J$. Gathering costs at most $420$ per
wire and travel costs at most $(2+264t)/J$. This gives~\eqref{price}.
\end{proof}

\section{Iteration and exact sorting}\label{finishsec}

\begin{lemma}\label{finish}
For fixed positive integer $A$, error at most $A$ can be reduced
to zero in $O_A(N)$ gates.
\end{lemma}
\begin{proof}
Pad high to blocks of width $A$ and sort each block. Visit adjacent
pairs of blocks forwards and then backwards, sorting their union
at each visit. Each such sort costs less than $(2A)^2$ gates by
repeatedly sweeping a maximum to the end of the remaining prefix.
There are $O(\ceil{N/A})$ visits.

Write $P_j$ for ones before the boundary after block $j$ and $Z_j$
for zeros after that same boundary, with $k$ blocks in all.
Use one prime after the forward pass and two after the return.
The forward visit to $j,j+1$ leaves
$P'_j=\max(P'_{j-1},P_{j+1}-A)$ since earlier blocks are fixed.
Induction from $P'_0=0$ and reflection give
\[
 P'_j=(P_{j+1}-A)_+\quad(0\le j<k),\qquad
 Z''_j=(Z'_{j-1}-A)_+\quad(1\le j\le k).
\]
With $z$ zeros this implies
\[
 Z''_j=\bigl(z-jA+(P_j-A)_+\bigr)_+=(z-jA)_+ .
\]
Indeed $P_j\le A$ if $jA\le z$, and otherwise $P_j\le A+jA-z$.
These are the sorted suffix counts at every block boundary.
Each block is internally sorted. Erase the sentinels.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Substitute $D=\ceil{154(R+32)/15}$ into~\eqref{price}. For clarity,
$D/2\le(77/15)R+165$ and $264t\le66R$, so
\[
 Q\le\left(\frac{77}{15}+1.794350+
       \frac{9(77/15)+8(1.794350)+66}{2^{20}}\right)R+586 .
\]
Dividing by $B=R-80$ at $R=2^{208}$ gives
$Q/B<6.927804026<6.927805$. The exact integer check, with
$J=2^{20}$ and $t=\floor{(B+9)/4}$, is
\begin{align*}
 U&=10^5(J+9)D+2(J+8)\cdot179435R+2\cdot10^5(420J+2+264t),\\
 10^6 U&\le6927805\cdot B\cdot 2\cdot10^5 J .
\end{align*}
Indeed $Q=U/(2\cdot10^5 J)$.

Start at $E_0=2^{\ceil{\lgx N}}$. Use Proposition~\ref{period}
while $E\ge r$ and $E/2^B\ge2^{20}$, each time erasing padding
and dividing the allowance by $2^B$. There are at most
$\ceil{\lgx N}/B$ periods. The allowances sum to at most
$2E_0\le4N$, so padding accounts for at most $4J^3N$ extra wires
over all periods. At exit the error is bounded by the fixed integer
$A=\max(r,2^{B+20})$. Lemma~\ref{finish} gives total cost at most
\[
 (Q/B)N\ceil{\lgx N}+4QJ^3N+O_A(N).
\]
Every choice is fixed before the input arrives. The index routing
and threshold arguments of Section~1 yield a standard sorter on
arbitrary keys. The empty network suffices for $N=1$. Removing
the ceiling changes only the linear term.
\end{proof}

\section{Reproducibility and formalization}\label{verify}

\paragraph{Rational checks.}
From the root of the SortForge repository~\cite{sortforge}, at
revision \href{https://github.com/sortforge/sortforge/tree/31d753e113f1869184d69ec15a49bedf2ef2d448}{\texttt{31d753e113f1}},
run the following with the Python standard library:
\begin{quote}\small
\verb|python3 paper/anc/image_collision.py|\\
\verb|python3 paper/anc/polar_sweep.py|
\end{quote}
The first program reads \verb|paper/anc/image_collision.json|.
The tags \texttt{P} and \texttt{Z} bisect the indicated coordinate
and \texttt{L} stores the four weights. The program checks all
seven sparse intervals and 842 leaves, the power inequality for
$\rho$ and the integer price. Run it with assertions enabled,
without \verb|-O|. The second program checks the stopped-tree
estimates and~\eqref{inner} against \verb|paper/anc/polar_sweep.json|.

\newpage
\subsection*{Lean proof}
The Boolean result is formalized in pure core Lean~4.35.0~\cite{lean},
without Mathlib. Build the final theorem from the repository root.
\begin{quote}\small
\verb|lake build ImageCollisionSort|
\end{quote}
The 14 modules with prefix \texttt{ImageCollision} comprise the
base module and the modules with suffixes
\texttt{Fiber}, \texttt{All}, \texttt{Log}, \texttt{Sparse},
\texttt{Cert}, \texttt{Cell}, \texttt{CellAux}, \texttt{Dual},
\texttt{Clip}, \texttt{Env}, \texttt{Decay}, \texttt{Bound} and
\texttt{Sort}. In particular \verb|mixed_fiber_sum_ge_one| in
\texttt{ImageCollisionFiber} gives the multiplicity estimate.
Theorems \verb|strip2_ok| through \verb|strip15_ok| in
\texttt{ImageCollisionCert} check the integer trees by
\verb|decide +kernel|. The module \texttt{ImageCollisionDual}
proves \verb|checkTree_sound| and combines the strips with the
sparse proof in \verb|lemma_dual|. No Python output is assumed.

For the fractional powers in~\eqref{pot} the formal proof works
with the variational upper bound
\[
 G_{s,t}(X,Y)=\frac{3X}{8s}+\frac{4Y}{8t}+\frac{s^3t^4}{8},
 \qquad s,t>0 .
\]
Its infimum is $X^{3/8}Y^{4/8}$ by arithmetic-geometric mean,
with equality for positive arguments when $X/s=Y/t=s^3t^4$.
Zero arguments follow by limits. In Lean the estimate is proved
for every positive rational $s,t$ without taking an infimum.
Using $s/(\rho w_i),t/(\rho v_i)$ at the clipped children gives
the bound $\rho G_{s,t}$ on their mean by~\eqref{weights}--\eqref{ay}.
To restore the slack, if the second parameter is below
$t_0=2^{-\floor{3R/2}}$, replace both parameters by
$s_0=2^{R+30},t_0$. Otherwise keep them. Since $X\le1$ the increase
is at most
\[
 \frac3{8s_0}+\frac{s_0^3t_0^4}{8}+\frac{3\eta}{2t_0}.
\]
This gives a rational version of the geometric error estimate.

The following declarations connect the four parts of the argument.
Names in the second column are relative to the first.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Namespace & Declaration & Result\\
\midrule
\texttt{ImageCollision}&\verb|exists_image_collision_delta_cover|&Proposition~\ref{cover}\\
\texttt{ReserveSweep}&\verb|exists_two_sided_reserve_sweep|&Lemma~\ref{sweep}\\
\texttt{PolarSweep}&\verb|hasPrescribedFamilyContractor|&Proposition~\ref{family}\\
\texttt{ReserveLiftTransfer}&\verb|exists_conditional_transfer_sort|&Sections~\ref{transfer}--\ref{finishsec}\\
\bottomrule
\end{tabular}
\end{center}
The last declaration uses the sweep and takes the family contractor
as a hypothesis. The third supplies it. In
\verb|proofs/ImageCollisionSort.lean| the theorem
\verb|rate_image_collision_6927805| checks the price. The theorem
\verb|exists_6927805_nlogn_sort| first leaves the contractor as a
parameter. The unconditional result can be inspected with
\begin{quote}\small
\verb|import ImageCollisionSort|\\
\verb|#print axioms ImageCollisionSort.exists_unconditional_lt7_nlogn_sort|
\end{quote}
The only axioms used are \verb|propext|, \verb|Classical.choice|
and \verb|Quot.sound|.

\newpage
\subsection*{The statement checked}
There is a natural number $C_0$ such that for every natural $N\ge1$
there is a list of pairs of natural numbers of length $L$ satisfying
\verb|IsSortingNet| on $N$ wires and
\[
 10^6 L\le6927805\,N\ceil{\lgx N}+C_0N .
\]
In \texttt{SubQuadraticSort}, \verb|applyCE| puts conjunction
and disjunction at the two indices, \verb|applyCEs| applies the list
in order and \verb|IsSorted| tests nondecreasing order on $[0,N)$.
The predicate \verb|IsSortingNet| requires this on every Boolean
input and $i<j<N$ at every gate. In \texttt{ReserveLiftCover},
\verb|log2Ceil| invokes \verb|log2CeilAux| with fuel $N$, counting
rounded-up halvings until the argument is at most one. After $k$
halvings it is $\ceil{N/2^k}$, giving the ceiling above.
The passage to arbitrary ordered keys is the threshold argument
of Section~1.


{\small
\begin{thebibliography}{9}
\setlength{\itemsep}{3pt}
\bibitem{aks}
M.~Ajtai, J.~Koml\'os, and E.~Szemer\'edi,
\href{https://doi.org/10.1007/BF02579338}{\emph{Sorting in $c\log n$ parallel steps}},
Combinatorica \textbf{3} (1983), 1--19.

\bibitem{lean}
L.~de~Moura and S.~Ullrich,
\href{https://doi.org/10.1007/978-3-030-79876-5_37}{\emph{The Lean 4 theorem prover and programming language}},
in Proc.\ 28th International Conference on Automated Deduction (CADE-28),
LNCS~12699, Springer, 2021, pp.~625--635.

\bibitem{goodrich}
M.~T.~Goodrich,
\href{https://doi.org/10.1145/2591796.2591830}{\emph{Zig-zag sort: A simple deterministic data-oblivious sorting algorithm running in $O(n\log n)$ time}},
in Proc.\ 46th Annual ACM Symposium on Theory of Computing (STOC),
2014, pp.~684--693.

\bibitem{knuth}
D.~E.~Knuth,
\emph{The Art of Computer Programming, Volume~3: Sorting and Searching},
2nd ed., Addison--Wesley, 1998, Section~5.3.4.

\bibitem{paterson}
M.~S.~Paterson,
\href{https://doi.org/10.1007/BF01840378}{\emph{Improved sorting networks with $O(\log N)$ depth}},
Algorithmica \textbf{5} (1990), 75--92.

\bibitem{seiferas}
J.~Seiferas,
\href{https://doi.org/10.1007/s00453-007-9025-6}{\emph{Sorting networks of logarithmic depth, further simplified}},
Algorithmica \textbf{53} (2009), 374--384.

\bibitem{subtree}
A.~Totomanov,
\emph{Sorting networks of size $7.324475\,N\log_2 N+O(N)$:
Entropy budgets in subtrees of a comparator network},
manuscript, December 2026.

\bibitem{sortforge}
A.~Totomanov,
\emph{SortForge: Lean 4 formalizations and verification scripts for comparator networks},
2026.\\
\url{https://github.com/sortforge/sortforge}.
\end{thebibliography}
}
\end{document}